\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,tikz,needspace}
\usepackage[expansion=false]{microtype}
\usepackage[bookmarksnumbered=true,hidelinks]{hyperref}
\hypersetup{
  pdftitle={The complexity of data skipping without balance constraints},
  pdfauthor={Yutong Zhang and Yaoran Yang}
}
\definecolor{ink}{RGB}{23,59,74}
\definecolor{accent}{RGB}{12,103,105}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\skipval}{\operatorname{skip}}
\newcommand{\scan}{\operatorname{scan}}
\newcommand{\bis}{\operatorname{bis}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\Poly}{\mathsf{P}}
\allowdisplaybreaks[1]
\title[Data skipping without balance constraints]
  {The complexity of data skipping without balance constraints}
\author[Y. Zhang]{Yutong Zhang}
\author[Y. Yang]{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{}

\begin{document}
\begin{abstract}
In $k$-MaxSkip, we partition the rows of a binary matrix into $k$
nonempty blocks. Each column contributes its weight times the size
of every block on which it vanishes. We prove the conjecture of
Sun, Franklin, Krishnan and Xin that maximizing the score without
balance constraints is NP-hard. For every fixed $k\ge2$, the decision
problem is NP-complete with unit weights and exactly three ones
per row and two per column, or vice versa. A rounding lemma for
cubic graphs recovers a bisection of the input graph from a
low-cost partition of the constructed graph.
With at most two ones per row and column, we give an
$(n+1)^{O(k)}\operatorname{poly}(\ell)$-time algorithm for $n$ rows
and input length $\ell$. For variable $k$, the problem is strongly
NP-complete even on incidence matrices of disjoint cycles with unit
weights. There the exponential time hypothesis rules out
$f(k)n^{o(k)}$ time for any computable $f$. Our reduction from
Minimum Bisection also proves NP-hardness of modularity maximization
on cubic graphs for every fixed community bound $k\ge2$ and every
fixed positive rational resolution.
\end{abstract}
\maketitle

\section{Introduction}
With exact block summaries, a query scans each block containing a
match and skips the rest. Suppose it matches exactly two tuples.
If they lie in distinct blocks of sizes $s$ and $t$, the query scans
$s+t$ tuples. If they share a block of size $u$, it scans $u$
tuples. For $k\ge3$ either cost can be larger. This dependence
on block size persists when every predicate matches two tuples and
every tuple matches three predicates.

Sun, Franklin, Krishnan and Xin
\cite[p.~1120, Problem 2 and Section 4.2]{sun} write
\textquotedblleft We conjecture that Problem 2, the variant that
does not have the balance constraint, is also NP-hard.\textquotedblright{}
The same conjecture appears in Sun's dissertation
\cite[Sections 3.4.1--3.4.2]{thesis}. Problem 2, called
$k$-MaxSkip, prescribes the number of blocks and allows every
positive block size.

Write $[p]=\{1,\ldots,p\}$. Let $V$ be the input collection of $n$
binary vectors of length $m$. They form the rows of
$X\in\{0,1\}^{n\times m}$, where $X_{vj}=1$ if tuple $v$ matches
feature $j$. The weight $w_j$ counts the queries represented by
feature $j$. For a nonempty block $P\subseteq[n]$, its union vector
has coordinates $u_j(P)=\bigvee_{v\in P}X_{vj}$.
For a partition $\mathcal P$ of $[n]$ into $k$ nonempty blocks define
\begin{equation}\label{eq:skip}
 \skipval(\mathcal P)=\sum_{P\in\mathcal P}|P|
       \sum_{j=1}^{m}w_j(1-u_j(P)).
\end{equation}
This is $C(\mathcal P)$ in equations (1)--(2) of \cite{sun}.
The score counts contributions by feature. If the workload consists
of $w_j$ copies of the predicate in column $j$ for each $j$, the
score counts skipped tuple--query pairs exactly. The conjecture
concerns the complexity of maximizing \eqref{eq:skip}.

The input lists the rows explicitly and encodes the nonnegative
integer weights in binary. The decision problem asks whether a
partition has score at least a given integer $B$. A certificate
assigns a label in $[k]$ to each row. A verifier checks that every
label occurs, computes the union vectors and evaluates \eqref{eq:skip}
in polynomial time. The sparse reductions in Sections~\ref{sec:two}
and~\ref{sec:alg} use distinct rows and unit weights, so the lower
bounds also hold when rows may repeat. Let $a$ and $b$ be upper bounds
on the row and column support sizes, respectively.

\begin{theorem}\label{th:classification}
For every fixed $k\ge2$ the following statements hold.
\begin{enumerate}
\item The threshold problem is NP-complete with exactly three ones
per row and two per column. It is also NP-complete with exactly
two per row and three per column. In both cases the weights are one,
the rows are pairwise distinct, and the columns are pairwise distinct.
\item If $a,b\le2$, or if $\min(a,b)\le1$, an optimal partition
can be computed in polynomial time whenever $n\ge k$.
\end{enumerate}
When $k$ is part of the input, the decision problem is strongly
NP-complete even with unit weights and exactly two ones in every
row and column.
\end{theorem}

For $k=2$, a reduction from Maximum Edge Biclique proves hardness
without support bounds. To obtain sparse instances for every
fixed $k\ge2$, we use a cubic graph and its incidence matrix.
Partitioning the rows amounts to partitioning vertices in one
orientation and edges in the other. Lemma~\ref{lem:round} relates
both partitions to bisections. The table classifies the decision
problem for each pair of support bounds at fixed $k\ge2$.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Row bound & $b\le1$ & $b=2$ & $b\ge3$\\
\midrule
$a\le1$ & polynomial & polynomial & polynomial\\
$a=2$   & polynomial & polynomial & NP-complete\\
$a\ge3$ & polynomial & NP-complete & NP-complete\\
\bottomrule
\end{tabular}
\end{center}

\section{The objective and earlier lower bounds}\label{sec:history}
Let $W_0=\sum_j w_j$. Maximizing \eqref{eq:skip} is equivalent to minimizing
\begin{equation}\label{eq:scan}
 \scan(\mathcal P)=nW_0-\skipval(\mathcal P)
 =\sum_{P\in\mathcal P}|P|\sum_{j:u_j(P)=1}w_j .
\end{equation}
Consider the incidence matrix of a hypergraph with nonempty edges,
as in \cite[Section 4.2]{sun}. For two blocks of sizes $n_1,n_2$,
let $m_i$ count edges contained in block $i$ and let $m_c$ count
edges meeting both blocks. With unit weights,
\[
 \scan=n_1m_1+n_2m_2+n m_c,\qquad
 \skipval=n_1m_2+n_2m_1 .
\]
Equation (3) of \cite{sun} uses $C$ for the scan cost. For
$n_1=n_2=n/2$, substituting $m_1+m_2=m-m_c$ gives
$\scan=n(m+m_c)/2$. The last expression in equation (4) of
\cite{sun} is twice this value. The factor does not affect the
minimizing bisections.

Even a zero cut can be suboptimal without balance. A clique of
order five and a separate vertex give scan cost $50$ when
separated. Moving one vertex of the clique to the singleton gives
$4\cdot10+2\cdot4=48$.

\subsection{Two blocks without support bounds}
Peeters \cite[Theorem 1]{peeters} proves that the maximum edge
biclique threshold problem is NP-complete. Given a bipartite graph
with nonempty left side $U$ and right side $Y$, complement its
$U$-by-$Y$ adjacency matrix, append an all-one row and assign each
column weight one. Take the biclique threshold $B\ge1$.
Of two blocks, only the one avoiding this row can contribute.
If its row set is $\varnothing\ne S\subseteq U$, its score is
\[
 |S|\bigl|\textstyle\bigcap_{v\in S}N(v)\bigr|.
\]
Every nonempty $S\subseteq U$ is feasible. All common neighbors
can be used as the right side of the biclique, and no other vertex
can be used. Thus the optimum is the maximum biclique edge count,
with value zero for an edgeless graph.
To distinguish repeated rows, double the original weights and add
for each $v\in U$ a unit-weight column zero only at $v$. This also
distinguishes every row from the appended row. The new columns add
one if $|S|=1$ and zero otherwise. Thus a biclique with at least
$B$ edges exists if and only if the new score is at least $2B$ for some partition.
The appended row and the new columns can have unbounded support.

\subsection{Related partition problems}
Yang et al.\ \cite[Problem 1]{qd} impose a minimum block size
and let the number of blocks vary. Setting the minimum to one
there permits singletons throughout. The source problem recalled
by Sheng et al.\ \cite[Section 4.2.1]{wisk} also has a size bound.
Liu, Li and Chen \cite[pp.~350--352]{survey} place the original
approach in the context of horizontal partitioning.

Brandes et al.\ \cite[Lemma 4.7 and Theorem 4.8]{brandes} use cliques to force
a bisection for two-community modularity. DasGupta and Desai
\cite[Theorem 4.1 and Lemma 4.3]{dd} obtain hardness on regular
graphs of degree $d\ge9$, a bound also recorded by Agdur et al.\
\cite[p.~1]{agdur}. Consider the vertex--edge incidence matrix of
a $d$-regular graph with $d\ge1$ and unit column weights. For
block sizes $s,n-s$, cut size $c$ and ordinary modularity $Q$,
\begin{equation}\label{eq:known}
 \skipval=d s(n-s)-nc/2,\qquad
 \frac{4\skipval}{dn^2}=Q+\frac{2s(n-s)}{n^2}.
\end{equation}
Indeed $Q=2s(n-s)/n^2-2c/(dn)$, and each internal edge skips
the opposite block. On the instances of \cite[Lemma 4.3]{dd},
there is a balanced maximizer of $Q$. It also maximizes
$2s(n-s)/n^2$, whose maximum is $1/2$. Hence a modularity threshold
$K$ corresponds to the score threshold
$\lceil dn^2(K+1/2)/4\rceil$. This proves two-block hardness at
those degrees. The estimate in \cite{dd} uses $3d-24>0$, which
fails for $d=3$. Berman and Karpinski \cite[Section 3]{bk} use a
cylindrical hexagonal mesh to round bounded-degree bisections.
Here the blocks can have arbitrary sizes. We use a toroidal grid
to bound the number of vertices that change blocks and the cut
edges that these changes can create.

\section{Rounding a partition of a cubic graph}\label{sec:round}
All graphs are finite, simple and undirected. Write $\partial_H S$
for the edges of $H$ with exactly one endpoint in $S$. A coloring
is a map $\lambda\colon V(H)\to[k]$. Adjacent vertices may share a
color and some labels may be unused. Write $P_i=\lambda^{-1}(i)$,
$s_i=|P_i|$, $c_i=|\partial_H P_i|$ and $c=\frac12\sum_i c_i$.
Thus $c$ counts the edges whose endpoints have different colors.

We reduce from Minimum Bisection on connected cubic graphs. Given
such a graph $G$ on $N=2q$ vertices and an integer $p$, it is NP-complete
to decide whether
\[
 \bis(G)=\min_{|S|=q}|\partial_G S|\le p .
\]
Jel\'{\i}nek et al.\ \cite[Section 2]{switch} give this restriction
even for triangle-free inputs, using the construction in the proof
of Theorem~2 of Bui et al.\ \cite{bui}. We may assume $N\ge4$ and
$0\le p\le3q$, since $G$ has $3q$ edges.

\subsection{A graph with three attachment vertices}
For integers $h,w\ge5$, take the Cartesian product
$C_h\mathbin{\square} C_w$ of two cycles. In this toroidal grid, replace each vertex by a
cycle of four vertices in compass order. Join east to west and north
to south across grid edges. Write $H_{h,w}$ for the resulting cubic
graph. A \emph{cell} is one of the four-cycles (Figure~\ref{fig:cell}). In a copy of $H_{h,w}$
with one vertex $x$ removed, the three neighbors of $x$ are the
\emph{ports}. They each have one free incidence.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.68pt,draw=ink,line cap=round]
\foreach \i in {0,1,2,3}{
 \foreach \j in {0,1,2}{
  \begin{scope}[shift={(\i*1.15,\j*1.15)}]
  \draw (0,.34)--(.34,0)--(0,-.34)--(-.34,0)--cycle;
  \foreach \a in {0,90,180,270} \fill[ink] (\a:.34) circle (1.55pt);
  \ifnum\i<3\draw (.34,0)--(.81,0);\fi
  \ifnum\j<2\draw (0,.34)--(0,.81);\fi
  \end{scope}
 }
}
\draw[black!25] (5,-.28)--(5,2.58);
\begin{scope}[shift={(7.05,1.15)}]
\draw (0,.86)--(-.86,0)--(0,-.86);
\draw (-.86,0)--(-1.41,0) (0,.86)--(0,1.45) (0,-.86)--(0,-1.45);
\draw (1.92,0)--(2.78,.86)--(3.64,0)--(2.78,-.86)--cycle;
\draw (2.78,.86)--(2.78,1.45) (2.78,-.86)--(2.78,-1.45) (3.64,0)--(4.16,0);
\draw[densely dotted,black!65,line width=1.1pt] (0,.86)--(.86,0)--(0,-.86) (.86,0)--(1.92,0);
\foreach \a/\b in {-.86/0,2.78/.86,3.64/0,2.78/-.86}
 \draw[fill=white] (\a,\b) circle (2pt);
\foreach \a/\b in {0/.86,0/-.86,1.92/0}
 \fill[accent] (\a,\b) circle (3.35pt);
\draw[fill=white,black!65] (.86,0) circle (2.3pt);
\node[above] at (.86,.08) {$x$};
\end{scope}
\end{tikzpicture}
\caption{Left, part of the expanded grid. Right, deleting $x$ leaves
three ports (solid circles). The dotted edges on the right are absent.
Each port receives one edge to another copy.}\label{fig:cell}
\end{figure}

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:smallcut}
If $\varnothing\ne S\subsetneq V(H_{h,w})$ and
$|\partial_{H_{h,w}}S|\le3$, then one of $S$ and its complement
is a singleton. Deleting any one vertex of $H_{h,w}$ leaves a
connected graph.
\end{lemma}
\begin{proof}
Fix such a cut. Each cell meeting both sides contributes at least
two cut edges. If no cell splits, the cut descends to the base grid.
Every row or column meeting both sides contributes at least two
edges, since it is a cycle. A mixed row and a mixed column therefore
give at least four cut edges. If all rows are constant, every column
is mixed and there are at least $2w$ cut edges. The case of
constant columns is symmetric.

Thus exactly one cell splits. Deleting its grid vertex leaves a
connected graph without bridges. Indeed all other rows are intact,
the damaged row attaches to them, and every remaining edge lies
on at least one of its two incident unit squares. At most one
intercell edge crosses the cut, so all intact cells are on the
same side. Each vertex of the split cell on the other side contributes
one more crossing edge in addition to the two on the cycle. There
can be only one such vertex. Finally, after deleting a single vertex
of the expanded grid, the other three vertices of its cell form a
path attached to the connected collection of intact cells.
\end{proof}

\begin{lemma}\label{lem:area}
If $S\subseteq V(H_{h,w})$, $|S|\le 2hw$, and
$b=|\partial_{H_{h,w}} S|$ satisfies $3b<2\min(h,w)$, then
$|S|\le 5b^2$.
\end{lemma}
\begin{proof}
At most $b/2$ cells split. The set $U$ of cells wholly in $S$
has at most $hw/2$ elements. Its grid boundary has size
$z\le b+4(b/2)=3b$. Indeed, edges from $U$ to cells disjoint
from $S$ count in $b$, and each split cell has four neighbors.
Let $R,C$ count rows and columns meeting both $U$ and its complement.
Each such line contributes at least two boundary edges. Hence
\[
 R+C\le z/2<\min(h,w),\qquad RC\le (R+C)^2/4\le z^2/16 .
\]
There is a constant row and a constant column. All constant lines
agree because rows and columns intersect. If they are full, every
cell outside $U$ lies at the intersection of two mixed lines,
so $hw-|U|\le RC\le z^2/16<hw/2$, a contradiction. Thus all
constant lines are empty and $|U|\le RC\le z^2/16$. For $b\ge1$,
\[
 |S|\le 4|U|+3b/2\le 9b^2/4+3b/2\le 5b^2 .
\]
For $b=0$ connectivity gives $S=\varnothing$.
\end{proof}

\subsection{Construction and rigidity}
Fix $k\ge2$ and an auxiliary integer $r\ge1$. Define
\begin{equation}\label{eq:scales}
 L=64rN,\quad M=4L^2-1,\quad T=2NL^2=q(M+1).
\end{equation}
Replace each vertex $v$ of $G$ by a copy of $H_{L,L}-x$, called
the vertex piece of $v$. Match the three edges incident with $v$
bijectively to its three ports. For each edge $uv$ of $G$, join
the two ports assigned to $uv$. Add $k-2$ disjoint copies of
$H_{L,qL}$, called anchors. The resulting graph $J$ is simple
and cubic. Each vertex piece has $M$ vertices and each anchor has
$T$, so
\[
 n=|V(J)|=NM+(k-2)T=kT-N,\qquad m=|E(J)|=3n/2.
\]
For fixed $k,r$ the graph has $O(N^3)$ vertices. A \emph{lift}
of a bisection of $G$ gives each anchor its own block. For each
side of the bisection, the union of its $q$ vertex pieces forms
one further block. The labels of these $k$ blocks may be permuted
arbitrarily. The two unions have size $qM=T-q$ each. Their cut
edges correspond bijectively to the edges of the bisection.

\begin{lemma}\label{lem:round}
Suppose a coloring of $V(J)$ with $k$ available labels has block
sizes $s_i$ and cut size $c$ satisfying
\begin{equation}\label{eq:window}
 c\le4N,\qquad |s_i-T|\le 3rNL\quad (i\in[k]).
\end{equation}
Recoloring every piece and anchor by its unique majority color
produces a lift. The cut decreases strictly unless the coloring
was already a lift. In particular $c\ge\bis(G)$.
\end{lemma}
\begin{proof}
For a piece or anchor $D$, let $H_D$ be its full expanded grid,
restoring $x$ in each vertex piece. Put
$b_{D,i}=|\partial_{H_D}(P_i\cap V(D))|$.
The restored vertex has no color. Each internal cut edge contributes
twice to the sum of these boundaries, each edge at a restored vertex
contributes once, and edges between pieces contribute nothing. Since $L=64rN$, we obtain
\begin{equation}\label{eq:minor}
 \sum_{D,i}b_{D,i}\le 2c+3N\le 11N,\qquad
 3b_{D,i}<2L .
\end{equation}
A class of size at most $|V(D)|/2$ in $D$ occupies at most half of
$H_D$. Lemma~\ref{lem:area} and \eqref{eq:minor} bound the total
size of all such classes by
\[
 5\sum_{D,i}b_{D,i}^2
 \le 5\Bigl(\sum_{D,i}b_{D,i}\Bigr)^2\le605N^2 .
\]
Without a strict majority, a single $D$ would contribute at least
$M>605N^2$ vertices. Thus every $D$ has a unique majority color,
and at most $605N^2$ vertices change color in total.

The resulting sizes $s'_i$ are of the form $a_iT+u_iM$, with
$a_i,u_i$ nonnegative integers. Moreover,
\[
 |s'_i-T|\le3rNL+605N^2<M-q .
\]
Indeed, $3rNL+605N^2\le797r^2N^2$ and
$M-q=16384r^2N^2-1-q$. If $a_i\ge1$, any anchor or piece in
addition to the first anchor gives $s'_i-T\ge M$. Hence
$(a_i,u_i)=(1,0)$. If $a_i=0$, then $T=qM+q$ and every multiple
of $M$ other than $qM$ is at distance at least $M-q$ from $T$.
Thus $u_i=q$. Exactly $k-2$ labels contain anchors, so the
recolored partition is a lift.

Recoloring a split anchor removes at least one cut edge by
connectivity and creates none. In a split vertex
piece let $e$ count the edges between its majority and the remaining
vertices and let $z$ count its ports outside the majority. In the
complete grid the majority has boundary $e+3-z$. Both sides of
this cut contain at least two vertices, since the smaller side
before restoring $x$ is nonempty and $x$ is outside the majority.
By Lemma~\ref{lem:smallcut},
\[
 e+3-z\ge4,\qquad e\ge z+1 .
\]
Recoloring the piece removes at least $e$ internal cut edges.
Every new external cut edge uses a recolored port, and distinct
new edges use distinct ports. Thus the total number of new cut
edges is at most the sum of $z$ over the split pieces, even if
both endpoints of an edge change color. The cut decreases
strictly whenever any piece or anchor splits.
\end{proof}

\section{Two orientations of the incidence matrix}\label{sec:two}
In the vertex--edge incidence matrix, the contribution of a cut
edge to the boundary term depends on the sizes of its two blocks.
For modularity the coefficient is constant. The next theorem gives
a range of coefficients for which both objectives select the same
partitions of $J$.

\begin{theorem}\label{th:transfer}
Let $J$ be the graph constructed in Section~\ref{sec:round}.
Let $w$ be the identity function or a positive constant function.
Put $W=w(T)$ and suppose $T/r\le W\le rT$. For each coloring
of $V(J)$ with $k$ available labels define
\[
 \Phi_w=3\sum_{i=1}^k(s_i-T)^2+\sum_{i=1}^k w(s_i)c_i .
\]
Its minimizers are precisely the lifts of minimum bisections, and
\begin{equation}\label{eq:transfer}
 \min\Phi_w=6q^2+2 w(T-q)\bis(G).
\end{equation}
\end{theorem}
\begin{proof}
Set $b_*=\bis(G)\le 3N/2$. In a lift of a minimum bisection only
the two blocks of size $T-q$ contribute to either sum. Each has
boundary $b_*$. The resulting value in \eqref{eq:transfer} is at
most $6q^2+3NW\le4NW$, since $w(T-q)\le W$ and $NW\ge NT/r\ge6q^2$.
Both terms of $\Phi_w$ are nonnegative, so a minimizer satisfies
\[
 |s_i-T|\le\sqrt{4NW/3}\le 2rNL,\qquad
 w(s_i)\ge(1-r/L)W .
\]
For $w(s)=s$, dividing the size deviation by $T=2NL^2$ bounds
the relative error by $r/L$. For constant $w$ we have $w(s_i)=W$.
As $\sum_i c_i=2c$, we get $2c(1-r/L)W\le4NW$ and hence $c\le4N$.
Lemma~\ref{lem:round} gives $c\ge b_*$. If $c>b_*$, integrality
gives $c\ge b_*+1$. Using $w(T-q)\le W$ yields
\begin{align*}
 \Phi_w-\bigl(6q^2+2w(T-q)b_*\bigr)
 &\ge 2W\bigl(1-(r/L)(b_*+1)\bigr)-6q^2\\
 &\ge 2W(1-1/32)-6q^2>0 .
\end{align*}
Here $b_*+1\le2N$ and $W\ge 2NL^2/r$. This contradicts
optimality, so $c=b_*$. If a piece or anchor split, the lift in
Lemma~\ref{lem:round} would give a bisection of $G$ with fewer
than $b_*$ cut edges. Thus the minimizer is a lift, and every
lift of a minimum bisection attains \eqref{eq:transfer}.
\end{proof}

\subsection{Three ones per row and two per column}
Take $r=1$. Index the rows by vertices of $J$ and the columns
by edges, with unit column weights. A block of size $s_i$ contains
$(3s_i-c_i)/2$ internal edges and meets $c_i$ further edges. It
therefore meets $(3s_i+c_i)/2$ edges, giving
\begin{equation}\label{eq:vertex}
 2\scan=3\sum_i s_i^2+\sum_i s_i c_i
 =3(2Tn-kT^2)+\Phi_w,\qquad w(s)=s .
\end{equation}
A bisection of size at most $p$ exists if and only if a partition
into $k$ nonempty blocks satisfies
\begin{equation}\label{eq:vthreshold}
 2\skipval\ \ge\ 2nm-3(2Tn-kT^2)-6q^2-2(T-q)p .
\end{equation}
This uses \eqref{eq:transfer} and the fact that every lift uses all
$k$ labels. A threshold on twice the score converts to one on
the score by taking a ceiling after division by two. The graph is
simple, so the columns are distinct. Two different vertices cannot
share their three incident edges, hence the rows are distinct as
well. For fixed $k$, the matrix has $nm=O(N^6)$ entries and the
threshold in \eqref{eq:vthreshold} has $O(\log N)$ bits. Both
can be constructed in polynomial time.

\subsection{Two ones per row and three per column}
In the transposed matrix the $m$ rows are edges of $J$ and the
$n$ columns are vertices. An edge block pays its size times the
number of vertices it meets. Let $t_i$ count edges of color $i$, and write
$d_i(v)$ for the number of them incident with $v$. Set
\[
 U=3T/2,\qquad D_i=\sum_{v:d_i(v)>0}(3-d_i(v)),\qquad D=\sum_i D_i.
\]
Summing $d_i(v)$ over vertices touched by color $i$ gives $2t_i$.
Adding $D_i$ contributes the deficit from three at each such vertex,
so their number is $(2t_i+D_i)/3$. Since $\sum_i t_i=m$, we have
\begin{equation}\label{eq:edge}
 \Psi=3\scan-2(2Um-kU^2)
      =2\sum_i(t_i-U)^2+\sum_i t_i D_i .
\end{equation}

\begin{lemma}\label{lem:plural}
Color each vertex by a most frequent incident edge color, with
arbitrary tie breaking. The resulting vertex coloring has
$c\le D/3$ and $|3s_i-2t_i|\le D/3$ for each $i$.
\end{lemma}
\begin{proof}
A mismatch is an incidence whose edge and vertex have different
colors. If $j$ distinct edge colors occur at a vertex, that vertex
contributes $3j-3$ to $D$. The three possibilities are
\[
\begin{array}{c|ccc}
  \text{positive multiplicities}&3&2+1&1+1+1\\ \hline
  \text{contribution to } D &0&3&6\\
  \text{mismatches}&0&1&2
\end{array}
\]
The total number of mismatches is $D/3$ for any choice in a tie.
Each crossing edge accounts for at least one mismatch.
For a fixed $i$ the number of incidences of color $i$ is $2t_i$
if counted by edges and $3s_i$ if counted by vertices.
Only mismatches can contribute to the difference.
\end{proof}

\begin{proposition}\label{prop:edge}
Let $r=1$ and $0\le p\le 3q$. Then $\bis(G)\le p$ if and only
if $E(J)$ has a partition into $k$ nonempty blocks satisfying
\begin{equation}\label{eq:edgegoal}
 \Psi\le36q^2+3Up .
\end{equation}
\end{proposition}
\begin{proof}
Lift a bisection of size $b_0\le p$. Give each edge the color
of one endpoint. The anchors each supply $U$ edges. If $x$ crossing
edges receive the first of the other two colors, the corresponding
two counts are
\[
 \frac{3(T-q)-b_0}{2}+x,\qquad
 \frac{3(T-q)-b_0}{2}+b_0-x .
\]
Since $0\le x\le b_0\le3q$, both counts lie in $[U-3q,U]$
and are positive. No two crossing edges share a port. Each port
has two internal incident edges, so exactly one endpoint of each
crossing has type $2+1$. All other vertices are monochromatic.
Consequently $D=3b_0$. Only two block sizes can differ from $U$,
and \eqref{eq:edge} gives
\[
 \Psi\le 2\cdot 2(3q)^2+UD\le36q^2+3Up .
\]

Conversely, suppose the bound holds. Since $U=3NL^2$,
\[
 36q^2+3Up\le5NU,\qquad
 |t_i-U|\le\sqrt{5NU/2}<3NL .
\]
Consequently $t_i\ge U/2$, so $(U/2)D\le\Psi\le5NU$ and
$D\le10N$. Lemma~\ref{lem:plural} gives $c\le D/3\le4N$. Since
$2U=3T$, it also gives
\[
 |s_i-T|\le\tfrac23|t_i-U|+D/9\le 2NL+10N/9\le3NL .
\]
Lemma~\ref{lem:round} now yields $D\ge3c\ge3\bis(G)$.
If $\bis(G)\ge p+1$, then
\begin{align*}
 \Psi-(36q^2+3Up)
 &\ge3(U-3NL)(p+1)-36q^2-3Up\\
 &=9N\bigl(L^2-L(p+1)-N\bigr)>0 ,
\end{align*}
where $p+1\le2N$ and $L=64N$. This contradicts feasibility.
\end{proof}

Since $\scan=mn-\skipval$, equations \eqref{eq:edge}
and \eqref{eq:edgegoal} give the integer threshold
\[
 \skipval\ge
 \left\lceil\frac{3mn-2(2Um-kU^2)-36q^2-3Up}{3}\right\rceil .
\]
It has $O(\log N)$ bits for fixed $k$. Transposition preserves
distinctness on both sides. This proves the two fixed-$k$
hardness claims of Theorem~\ref{th:classification}.

\section{Proof of the \texorpdfstring{$k$}{k}-MaxSkip conjecture}\label{sec:derive}
Fix $k\ge2$. Given an instance $(G,p)$ of cubic Minimum Bisection,
construct the vertex--edge incidence matrix of $J$ and the threshold
in \eqref{eq:vthreshold}. Each column represents one predicate of
weight one. The partition must have $k$ nonempty blocks of
arbitrary sizes. A bisection of size at most $p$ lifts to a
partition meeting the threshold. If $\bis(G)>p$, Theorem~\ref{th:transfer}
places every partition strictly below it. An optimizer for Problem~2
of \cite{sun} would therefore decide cubic Minimum Bisection with
one call followed by a polynomial-time evaluation of \eqref{eq:skip}.
This proves NP-hardness for every fixed $k\ge2$. Restricting the
input to $k=2$ proves NP-hardness when $k$ is supplied as input.

The hard instances are realizable with a fixed relational schema.
Number the predicates and store each tuple as the sorted triple
of its incident edge identifiers. Run once for each identifier $j$
the selection on $R(x,y,z)$ defined by
$(x=j)\lor(y=j)\lor(z=j)$. The block can be skipped precisely
when it has no such tuple. This realizes the specified matrix
using one first-order query template, with summaries giving exact
presence bits. For the transpose, store ordered endpoint pairs
and use two equality tests.

For $n>0$ a partition exists exactly when $1\le k\le n$.
The cases $k=1$ and $k=n$ give the single block and the singleton
partition, respectively. For $n=0$ only the empty partition with
$k=0$ is feasible. It scores zero, as does any feasible partition
for an empty workload.

Splitting a block preserves the contribution of every column that
vanishes on it. All further contributions are nonnegative. Thus
for $1\le k\le n$ we can refine any partition with fewer than $k$
blocks to one with exactly $k$ blocks without decreasing the score.
Both versions have the same optimum.

\section{Consequences for community detection and approximation}
\label{sec:mod}
Let a graph have $m>0$ edges and let $e_i$ count the edges inside
block $i$. With $\operatorname{vol}(P_i)$ the sum of its degrees,
the modularity at resolution $\gamma$ is
\[
 Q_\gamma=\sum_i\left(\frac{e_i}{m}-
       \gamma\left(\frac{\operatorname{vol}(P_i)}{2m}\right)^2\right).
\]
At $\gamma=1$ this is the ordinary modularity in \eqref{eq:known}.
In \eqref{eq:vertex} a cut edge between blocks $i$ and $j$
contributes $s_i+s_j$ to the boundary term. In $Q_\gamma$ each
cut edge reduces the first sum by $1/m$. This gives the constant
weight case of Theorem~\ref{th:transfer}.

\begin{corollary}\label{cor:mod}
For every fixed $k\ge2$ and fixed rational $\gamma>0$, the
following problem is NP-complete. Given a simple cubic graph and
a rational $K$, does some partition into exactly $k$ communities
satisfy $Q_\gamma\ge K$? The same holds for at most $k$ communities.
For $k=2$ the graph may be required to be connected.
\end{corollary}
\begin{proof}
Choose $r=\lceil\max(1,\gamma,k/\gamma)\rceil$ before constructing
$J$. As $T\le n\le kT$, the constant $w(s)=n/\gamma$ satisfies
$T/r\le w(T)\le rT$. Since $2m=3n$,
\begin{align*}
 Q_\gamma&=1-\frac{2c}{3n}-\frac{\gamma}{n^2}\sum_i s_i^2,\\
 \frac{3n^2}{\gamma}(1-Q_\gamma)
 &=3\sum_i s_i^2+\frac{n}{\gamma}\sum_i c_i
 =3(2Tn-kT^2)+\Phi_w .
\end{align*}
A partition into at most $k$ communities can be padded with empty
classes without changing $Q_\gamma$. By Theorem~\ref{th:transfer}
every maximizer then uses all $k$ labels, so both versions have
the same optimum. Thus $\bis(G)\le p$ if and only if this optimum
is at least
\[
 1-\frac{\gamma}{3n^2}
 \left(3(2Tn-kT^2)+6q^2+\frac{2np}{\gamma}\right).
\]
This rational has polynomial bit length. The certificate is the
partition. For $k=2$ there are no anchors, and the vertex pieces
are connected by Lemma~\ref{lem:smallcut} and joined along $G$.
\end{proof}

\begin{corollary}\label{cor:scheme}
For every fixed $k\ge2$, neither maximizing skips nor minimizing
scans has a fully polynomial-time approximation scheme on either
hard matrix class of Theorem~\ref{th:classification}, unless
$\Poly=\NP$.
\end{corollary}
\begin{proof}
Both objectives are integers between zero and $nm$ on these
instances. For $\varepsilon=1/(nm+1)$, a feasible solution within
$1-\varepsilon$ for maximization or $1+\varepsilon$ for minimization
has absolute error below one and hence attains the integer optimum.
Since the matrix is explicit, $1/\varepsilon=nm+1$ is polynomial
in the input length. A fully polynomial-time scheme would therefore
solve the threshold problem in polynomial time. A scheme polynomial
only for fixed $\varepsilon$ need not have this property.
\end{proof}

\section{Exact algorithms and the dependence on \texorpdfstring{$k$}{k}}\label{sec:alg}
Let $n,m$ again denote the numbers of rows and columns, and let
$\ell$ denote the input length in bits. We assume $1\le k\le n$
after the feasibility check in Section~\ref{sec:derive}. An empty
column contributes zero to \eqref{eq:scan}.

\begin{proposition}\label{prop:easy}
If each column has at most one match, one can optimize even for
variable $k$ using $O(kn^2)$ arithmetic operations after reading
and sorting the data. If each row has at most one match or both
support bounds are at most two, one can optimize in
$(n+1)^{O(k)}\operatorname{poly}(\ell)$ time.
\end{proposition}
\begin{proof}
For column support at most one, let $z_v$ be the total weight of
columns supported only on row $v$. Then
$\scan=\sum_i |P_i|\sum_{v\in P_i} z_v$.
If $z_u\ge z_v$ and $u,v$ lie in blocks of sizes $s\ge t$,
exchanging them reduces the cost by $(s-t)(z_u-z_v)\ge0$.
Order the blocks by nondecreasing size. By these exchanges some
optimum consists of consecutive segments in the order
$z_1\ge\cdots\ge z_n$. Put $Z_j=\sum_{v=1}^j z_v$ and $Z_0=0$.
Let $A(t,j)$ be the minimum cost of partitioning the first $j$
rows into $t$ nonempty segments. For $1\le t\le j$ the recurrence
\[
 A(t,j)=\min_{t-1\le h<j}
  \{A(t-1,h)+(j-h)(Z_j-Z_h)\}
\]
tries every possible last segment. Start with $A(0,0)=0$, using
infinity for infeasible entries. All segmentations are feasible,
so $A(k,n)$ is exact.

For row support at most one, equal rows may be gathered together
when at most $k$ blocks are permitted. Indeed, among blocks
containing a copy choose one with minimum total weight of hit
columns. Moving every other copy there adds no feature to that
block. Each removed copy saves at least as much as the receiving
block charges, and any lost features only reduce the cost.
Discard empty blocks. Doing this once per row type never splits
a type already gathered. Each nonzero type now corresponds to
one distinct column. List the types by multiplicities $a_j$ and
column weights $z_j$, giving the zero type weight zero.

Enumerate $s\in\{0,\ldots,n\}^k$ with $\sum_i s_i=n$.
Start at the all-zero count vector with cost zero. Process the types
in order, retaining the least cost for each vector of current sizes.
Placing type $j$ in block $i$ increases its size by $a_j$ and charges
$s_i z_j$. Reject overflow and retain only the terminal state $s$.
Each nonempty column occurs in exactly one type, so these charges
sum to the scan cost. Minimize over $s$ and refine to exactly $k$
blocks as in Section~\ref{sec:derive}.

Finally assume both supports are at most two. Turn every two-row
column into an edge on the rows. Combine parallel edges by adding
their weights, and retain single-row columns as vertex weights
$z_v$. Write $w_{uv}$ for the resulting edge weights and set
$z_v=0$ if there is no single-row column at $v$. The simple graph
has maximum degree two, so its components are paths, cycles and
isolated vertices. Enumerate positive integer vectors $s$ with
$\sum_i s_i=n$. For labels $\lambda_v$ with these counts, the
vertex and edge costs are
\[
 z_v s_{\lambda_v},\qquad
 w_{uv}\left(s_{\lambda_u}
       +\mathbf1_{\lambda_v\ne\lambda_u}s_{\lambda_v}\right).
\]
Their sum is \eqref{eq:scan}. For each $s$, start with all counts
and the cost equal to zero. Traverse one component at a time in
path or cyclic order. A state records the counts of all labels,
the preceding label and, on a cycle, the first label. Assigning
label $i$ increases its count by one and is allowed only if the
new count is at most $s_i$. Charge the vertex and the incoming
edge, if present. On a cycle, use the first label to charge the
closing edge. At the end of a component retain only the counts.

Two partial assignments in the same state admit the same
continuations with the same additional costs. Induction on the
traversal therefore allows us to keep only the minimum cost per
state. Take the terminal value at counts $s$ and minimize over $s$.
There are at most $(n+1)^k$ size vectors and $(n+1)^k(k+1)^2$
states per layer for each vector, with at most $k$ transitions
per state. All costs have polynomial bit length. Predecessor
pointers recover an optimal partition in each algorithm.
\end{proof}

\subsection{A variable number of blocks}
On disjoint cycles the scan cost attains its lower bound exactly
when the cycle lengths admit an equal-sum partition.

\begin{lemma}\label{lem:cycles}
Let $k,B$ be positive integers and let $a_1,\ldots,a_h$ be
positive integers summing to $kB$. Form the incidence matrix of the disjoint union
of cycles $C_{3a_j}$ with unit weights. It has $n=m=3kB$.
The optimum scan cost equals $n^2/k$ if and only if the integers
can be grouped into $k$ classes of sum $B$ each.
\end{lemma}
\begin{proof}
Let $s_i=|P_i|$ and $c_i=|\partial P_i|$ in the union of cycles.
The block has $(2s_i-c_i)/2$ internal edges and $c_i$ boundary
edges, so it meets $s_i+c_i/2$ edges. Thus
\[
 \scan-\frac{n^2}{k}
  =\sum_i(s_i-n/k)^2+\frac12\sum_i s_i c_i\ge0 .
\]
Equality requires all sizes equal and no crossing edge, hence every
connected cycle lies in one class. Its size is $3a_j$, proving
necessity. Assigning the cycles according to such a grouping gives
equality. Scaling by three ensures that even an item of size one
produces a simple cycle.
\end{proof}

\Needspace{7\baselineskip}
\begin{theorem}\label{th:variable}
On the matrices of Lemma~\ref{lem:cycles}, with $k$ part of the
input, the threshold problem is strongly NP-complete and
$\mathsf{W[1]}$-hard with respect to $k$. Under the exponential
time hypothesis (ETH) it has no $f(k)n^{o(k)}$ algorithm for any
computable $f$.
\end{theorem}
\begin{proof}
Use score threshold $n^2-n^2/k$. For strong NP-hardness take
3-Partition \cite[SP15]{gj} with $3k$ items,
$B/4<a_j<B/2$ and total $kB$. A group of sum $B$ necessarily
has three items. On the strongly NP-hard subfamily with $B$
polynomially bounded in $k$, the $3kB$ rows and columns can be
written in polynomial time. The matrix is binary, the weights
are one and the threshold is at most $n^2$. Together with membership
in NP this gives strong NP-completeness.

For parameterized hardness start from Unary Bin Packing with $k$
bins of capacity $B$, which is $\mathsf{W[1]}$-hard by
Jansen et al.\ \cite[Theorem 2]{bin}. Assume $k\ge1$. Discard
zero-size items and let $h$ and $A$ be the number and total size
of the remaining items. Reject if an item exceeds $B$ or if
$A>kB$. Otherwise accept if $B\ge A$ or $k\ge h$, since one bin
or one bin per item suffices. These cases may be mapped to fixed
yes and no instances of Lemma~\ref{lem:cycles}, with $k=B=2$
and lists $(2,2)$ and $(1,3)$, respectively.

In the remaining cases $k<h$ and $B<A$, so $kB<hA$ is polynomial
in the unary item encoding even if $B$ is encoded in binary. Add
$kB-A$ unit items. Every packing extends to an exact packing by
filling unused space, and deleting the added items recovers a
packing of the original instance. Lemma~\ref{lem:cycles} now gives
a polynomial-size instance with the same $k$.

For the exponent, use the full version of Bringmann, D{\"u}rr
and W{\k e}grzycki \cite[Lemma 4.1]{tight}. Under ETH there is
$\delta>0$ such that for every fixed $k\ge2$, partitioning a
multiset of $h$ items into $k$ prescribed sums $b_i$ with
$B=\max_i b_i$ admits no $O(B^{\delta k}2^{\delta h})$
algorithm. It suffices to consider the hard instances constructed in
the proof of that lemma. Their targets and items are positive,
the totals agree and each item has size at most $B$.

Following \cite[Lemma 8.10]{tight}, add a marker of size $3B-b_i$
for each target $b_i$ and prescribe equal sums $3B$. The new total
is $\sum_i b_i+\sum_i(3B-b_i)=3kB$. Two markers cannot share
a group since each is at least $2B$. There are $k$ groups and $k$
markers, hence each group contains exactly one. Removing the
marker for $b_i$ leaves sum $b_i$, and adding it reverses the
construction. Lemma~\ref{lem:cycles} gives $n=9kB$ rows. Writing
the matrix takes $O((kB)^2)$ time. An algorithm running in time
$f(k)n^{g(k)}$ with $g(k)=o(k)$ would solve the prescribed-sum
problem in time
\[
 (h+k+B)^{O(1)}+f(k)(9kB)^{g(k)}
\]
on these instances. Fix $k$ large enough that both the constant
polynomial exponent and $g(k)$ are below $\delta k$. Factors
depending only on $k$ are then constant, and any polynomial
in $h$ is $O(2^{\delta h})$. The resulting time
$O(B^{\delta k}2^{\delta h})$ contradicts \cite[Lemma 4.1]{tight}.
\end{proof}

This proves Theorem~\ref{th:classification} together with
Section~\ref{sec:two} and Proposition~\ref{prop:easy}.
For $a,b\le2$, the exponent in the dynamic program is linear
in $k$, and under ETH no sublinear exponent suffices.

\section{Conclusion}
For every fixed $k\ge2$, raising either support bound from two to
three while keeping the other at two yields an NP-complete
decision problem. With vertices as rows the optimum determines
the bisection width directly. With edges as rows the incidence
mismatches bound the cut after conversion to vertex labels.
When $k$ is part of the input, disjoint cycles already suffice to
encode exact packing.

\section*{AI disclosure}
GPT-6.3 Astra provided the proof presented in this paper.
The authors revised and formalized it.

\begingroup
\small
\bibliographystyle{unsrt}
\bibliography{references}

@inproceedings{sun,
 author={Liwen Sun and Michael J. Franklin and Sanjay Krishnan and Reynold S. Xin},
 title={Fine-grained partitioning for aggressive data skipping},
 booktitle={Proceedings of the 2014 ACM SIGMOD International Conference on Management of Data},
 pages={1115--1126}, year={2014}, doi={10.1145/2588555.2610515},
 note={\doi{10.1145/2588555.2610515}}}

@phdthesis{thesis,
 author={Liwen Sun}, title={Skipping-oriented Data Design for Large-Scale Analytics},
 school={University of California, Berkeley}, year={2017},
 note={\href{https://www2.eecs.berkeley.edu/Pubs/TechRpts/2017/EECS-2017-203.pdf}{EECS-2017-203}, Chapter 3}}

@article{peeters,
 author={Ren{\'e} Peeters}, title={The maximum edge biclique problem is {NP}-complete},
 journal={Discrete Applied Mathematics}, volume={131}, number={3}, pages={651--654},
 year={2003},doi={10.1016/S0166-218X(03)00333-0},note={\doi{10.1016/S0166-218X(03)00333-0}}}

@inproceedings{qd,
 author={Zongheng Yang and Badrish Chandramouli and Chi Wang and Johannes Gehrke and Yinan Li and Umar Farooq Minhas and Per-{\AA}ke Larson and Donald Kossmann and Rajeev Acharya},
 title={{Qd-tree}: Learning data layouts for big data analytics},
 booktitle={Proceedings of the 2020 ACM SIGMOD International Conference on Management of Data},
 pages={193--208},year={2020},doi={10.1145/3318464.3389770},note={\doi{10.1145/3318464.3389770}}}

@article{wisk,
 author={Yufan Sheng and Xin Cao and Yixiang Fang and Kaiqi Zhao and Jianzhong Qi and Gao Cong and Wenjie Zhang},
 title={{WISK}: A workload-aware learned index for spatial keyword queries},
 journal={Proceedings of the ACM on Management of Data}, volume={1},number={2},
 pages={187:1--187:27},year={2023},doi={10.1145/3589332},note={\doi{10.1145/3589332}}}

@article{survey,
 author={Peng-Ju Liu and Cui-Ping Li and Hong Chen},
 title={Enhancing storage efficiency and performance: A survey of data partitioning techniques},
 journal={Journal of Computer Science and Technology},volume={39},number={2},pages={346--368},year={2024},
 doi={10.1007/s11390-024-3538-1},note={\doi{10.1007/s11390-024-3538-1}}}

@article{brandes,
 author={Ulrik Brandes and Daniel Delling and Marco Gaertler and Robert G{\"o}rke and Martin Hoefer and Zoran Nikoloski and Dorothea Wagner},
 title={On modularity clustering}, journal={IEEE Transactions on Knowledge and Data Engineering},
 volume={20},number={2},pages={172--188},year={2008},doi={10.1109/TKDE.2007.190689},note={\doi{10.1109/TKDE.2007.190689}}}

@article{dd,
 author={Bhaskar DasGupta and Devendra Desai},
 title={On the complexity of {Newman}'s community finding approach for biological and social networks},
 journal={Journal of Computer and System Sciences},volume={79},number={1},pages={50--67},year={2013},
 doi={10.1016/j.jcss.2012.04.003},note={\doi{10.1016/j.jcss.2012.04.003}}}

@article{agdur,
 author={Vilhelm Agdur and Jessica Enright and Laura Larios-Jones and Kitty Meeks and Fiona Skerman and Ella Yates},
 title={Approximating temporal modularity on graphs of small underlying treewidth},
 journal={Theoretical Computer Science},volume={1088},pages={116270},year={2026},
 doi={10.1016/j.tcs.2026.116270},note={\doi{10.1016/j.tcs.2026.116270}}}

@techreport{bk,
 author={Piotr Berman and Marek Karpinski},title={Approximation hardness of bounded degree {MIN-CSP} and {MIN-BISECTION}},
 institution={Electronic Colloquium on Computational Complexity},year={2001},number={TR01-026},
 note={\href{https://eccc.weizmann.ac.il/report/2001/026/}{ECCC report}}}

@article{bui,
 author={T. N. Bui and S. Chaudhuri and F. T. Leighton and M. Sipser},
 title={Graph bisection algorithms with good average case behavior},journal={Combinatorica},
 volume={7},number={2},pages={171--191},year={1987},doi={10.1007/BF02579448},note={\doi{10.1007/BF02579448}}}

@article{switch,
 author={V{\'i}t Jel{\'i}nek and Eva Jel{\'i}nkov{\'a} and Jan Kratochv{\'i}l},
 title={On the hardness of switching to a small number of edges},
 journal={Journal of Graph Theory},volume={113},number={2},pages={237--251},year={2026},
 doi={10.1002/jgt.70063},note={\doi{10.1002/jgt.70063}}}

@book{gj,
 author={Michael R. Garey and David S. Johnson},title={Computers and Intractability: A Guide to the Theory of {NP}-Completeness},
 publisher={W. H. Freeman}, year={1979},note={Problem SP15}}

@article{bin,
 author={Klaus Jansen and Stefan Kratsch and D{\'a}niel Marx and Ildik{\'o} Schlotter},
 title={Bin packing with fixed number of bins revisited},
 journal={Journal of Computer and System Sciences},volume={79},number={1},pages={39--49},year={2013},
 doi={10.1016/j.jcss.2012.04.004},note={\doi{10.1016/j.jcss.2012.04.004}}}

@inproceedings{tight,
 author={Karl Bringmann and Anita D{\"u}rr and Karol W{\k e}grzycki},
 title={Tight {(S)ETH}-based lower bounds for pseudopolynomial algorithms for bin packing and multi-machine scheduling},
 booktitle={Proceedings of the 58th Annual ACM Symposium on Theory of Computing},
 pages={2094--2105},year={2026},doi={10.1145/3798129.3800913},
 note={\doi{10.1145/3798129.3800913}. \href{https://arxiv.org/abs/2603.12999}{Full version}, Lemmas 4.1 and 8.10}}
\endgroup
\end{document}